\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\sB}{s_{\mathrm B}}
\newcommand{\pre}{\operatorname{pre}}
\newcommand{\bl}[1]{\overline{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\begin{document}
\title{Fibers of the type-B stack-sorting map: a proof of a conjecture of Defant}
\hypersetup{pdftitle={Fibers of the type-B stack-sorting map: a proof of a conjecture of Defant},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 26 December 2026}
\maketitle
\begin{abstract}
Defant introduced stack-sorting maps for Coxeter groups and conjectured that for odd $n$ every element of the hyperoctahedral group $B_n$ has an even number of preimages under the type-B stack-sorting map $\sB$. We prove this conjecture. In particular, no element has exactly one preimage if $n$ is odd, which Defant stated as a separate conjecture. The proof describes $\sB(w)$ by the right-to-left minima of one half of $w$ and then gives an involution without fixed points on every fiber. This part is formalized in Lean~4. We also answer a question of Defant: if $n$ is even and an element in the image of $\sB$ has $n/2$ right descents, which is the largest possible number, then it has exactly one preimage.
\end{abstract}

\section{Introduction}
West's stack-sorting map $s$ sends a permutation to the postorder reading of its decreasing binary plane tree. Defant \cite{defant} defined a stack-sorting operator for every semilattice congruence on the weak order of a Coxeter group. For the sylvester congruence on the symmetric group this operator is $s$. For the hyperoctahedral group $B_n$ there is a canonical analogue $\sB:B_n\to B_n$, which comes from one of the type-B Tamari lattices \cite[Section~7]{defant}. The following theorem is \cite[Conjecture~9.1]{defant}.

\begin{theorem}\label{thm:main}
If $n\ge1$ is odd, then $|\sB^{-1}(v)|$ is even for every $v\in B_n$.
\end{theorem}

\begin{corollary}[{\cite[Conjecture~9.2]{defant}}]\label{cor:one}
If $n\ge1$ is odd, then $|\sB^{-1}(v)|\ne1$ for every $v\in B_n$.
\end{corollary}

For West's map the analogous statement, with $n$ even, is well known. A permutation in $S_n$ with exactly one preimage under $s$ is called uniquely sorted, and there are such permutations only for odd $n$ \cite{dem}. Theorem~7.3 in \cite{defant} says that an element of the image of $\sB$ has at most $\lfloor n/2\rfloor$ right descents. We also answer \cite[Question~9.3]{defant}.

\begin{proposition}\label{prop:desc}
Let $n\ge2$ be even, and let $v\in B_n$ be an element of the image of $\sB$ with exactly $n/2$ right descents. Then $|\sB^{-1}(v)|=1$.
\end{proposition}

The converse is false; see \cite[Section~9.4]{defant}.

\section{The map}\label{sec:map}
In \cite{defant} the group $B_n$ consists of the permutations $w\in S_{2n}$ with $w(2n+1-i)=2n+1-w(i)$. We replace the values $1,\dots,2n$ by $-n,\dots,-1,1,\dots,n$ in increasing order. Then $w$ is a word $f_1\cdots f_n\,\bl{f_n}\cdots\bl{f_1}$, where $\bl x=-x$, and $w$ is determined by its left half $f=f_1\cdots f_n$. The left halves are the words of $n$ nonzero integers with the absolute values $1,\dots,n$ in some order.

By \cite[Equation~(4)]{defant}, $\sB(w)$ is the postorder reading of a decreasing permutree. To construct this tree, one plots $w$ and draws a vertical wall from every point: upwards for the $n$ points in the left half and downwards for the $n$ points in the right half. The edges of the tree go upwards and do not cross the walls. Let $x$ and $y$ be the values of $w$ at the positions $i<j$. If $x<y$, then $x$ comes before $y$ in the postorder reading. If $x>y$, then $y$ comes before $x$ if there is an increasing path from $y$ to $x$ that does not cross a wall, and otherwise $x$ comes before $y$. Such a path passes the positions between $j$ and $i$ from right to left. It must be above the points in the right half and below the points in the left half. So it exists if and only if
\begin{equation}\label{eq:comp}
 \max\bigl(\{y\}\cup\{w(k):i<k<j,\ k>n\}\bigr)<\min\bigl(\{x\}\cup\{w(k):i<k<j,\ k\le n\}\bigr).
\end{equation}
We write $x\prec y$ if $x$ comes before $y$ in $\sB(w)$. The condition \eqref{eq:comp} does not change if we rotate the plot by $180^\circ$. So $x\prec y$ implies $\bl y\prec\bl x$, and $\sB(w)$ is again determined by its left half.

\begin{example}
Let $n=4$ and $w=82345671$ in the notation of \cite{defant}, so $f=4\,\bl3\,\bl2\,\bl1$. No single wall separates the values $8$ and $1$, but there is no increasing path between them, because it would have to pass above $7$ and then below $2$. So \eqref{eq:comp} is false for this pair, and $\sB(w)=28345617$, in agreement with \cite[proof of Theorem~7.2]{defant}. The remark in \cite[Section~6.1]{defant} that two vertices are comparable if they are not separated by a wall holds when all walls between them have the same direction, but not in general. We use the definition by paths.
\end{example}

\section{Blocks}\label{sec:blocks}
Let $f$ be a left half, and let $c_1<c_2<\dots<c_k=f_n$ be its right-to-left minima. We write
\[
 f=B_1\,c_1\,B_2\,c_2\cdots B_k\,c_k .
\]
All entries of $B_i$ are greater than $c_i$. Conversely, let a set of pairs $(c_i,B_i)$ be given such that every entry of $B_i$ is greater than $c_i$ and the absolute values of all entries are $1,\dots,n$. If we sort the pairs by $c_i$, we get a left half with these blocks. So the left halves correspond bijectively to these sets of pairs.

Let $B$ be a word of distinct integers. If $B$ is not empty and $a$ is its smallest entry, we write $B=LaR$. We define $\pre(B)=a\,\pre(L)\,\pre(R)$, and $\pre(B)$ is empty if $B$ is empty. This is the preorder reading of the \emph{tree} of $B$, that is, of the binary plane tree with in-order reading $B$ whose labels increase away from the root. Up to a reversal of the order of the values and of the word, this is West's map. For a word $u=u_1\cdots u_m$ let $\bl u=\bl{u_m}\cdots\bl{u_1}$. The \emph{chunk} of a pair $(c,B)$ is
\[
 C(c,B)=\begin{cases}c\,\pre(B)&\text{if }c<0,\\ \bl{\pre(B)}\;\bl c&\text{if }c>0.\end{cases}
\]

\begin{lemma}\label{lem:struct}
The left half of $\sB(w)$ is the product of the chunks $C(c_i,B_i)$ in the order of decreasing $|c_i|$.
\end{lemma}
\begin{proof}
For an entry $x=f_p$ of the left half let $\lambda(x)=\min(f_p,\dots,f_n)$, and let $\lambda(\bl x)=-\lambda(x)$. So $\lambda(x)=c_i$ if $x=c_i$ or $x$ is in $B_i$. We claim that $\lambda(x)<\lambda(y)$ implies $x\prec y$ for all values $x,y$ of $w$.

Let $x=f_p$ and $y=f_q$. Since $\lambda(x)<\lambda(y)$, we have $p<q$, and $\lambda(x)=f_r$ with $p\le r<q$. If $x<y$, then $x\prec y$. If $x>y$, then $f_r=\lambda(x)<\lambda(y)\le y<x$. So $p<r<q$ and \eqref{eq:comp} is false for the positions $p<q$, and again $x\prec y$. By rotation, the claim also holds if $x$ and $y$ are both in the right half. Now consider $f_p$ and $\bl{f_q}$. The entries of the left half behind $f_p$ and the entries of the right half before $\bl{f_q}$ are all between them, and so \eqref{eq:comp} says that $-\lambda(f_q)<\lambda(f_p)$. So $\bl{f_q}\prec f_p$ if and only if $\lambda(\bl{f_q})<\lambda(f_p)$. The two numbers are not equal, because the absolute values of the $f_i$ are distinct and nonzero. This proves the claim.

The values $x$ with $\lambda(x)=-|c_i|$ are the entries of $C(c_i,B_i)$, and the values with $\lambda(x)=|c_i|$ are their negatives. By the claim, $\sB(w)$ starts with the entries of the chunks in the order given in the lemma, and these are $n$ entries. It remains to find the order inside one chunk. By rotation, we may consider the entries of $B_ic_i$. For positions $p<q$ in the left half, \eqref{eq:comp} says that $f_q$ is smaller than all of $f_p,\dots,f_{q-1}$. So $c_i$ comes before all entries of $B_i$. Let $LaR$ be a factor of $B_i$ such that $a$ is its smallest entry. Then $a$ comes before the entries of $L$ and of $R$, and the entries of $L$ come before those of $R$, because $a$ is between them and is smaller. By induction, the entries of $B_i$ are in the order $\pre(B_i)$.
\end{proof}

For example, $f=4\,\bl3\,\bl2\,\bl1$ has the pairs $(\bl3,4)$, $(\bl2,\emptyset)$, and $(\bl1,\emptyset)$, and the left half of $\sB(w)$ is $\bl3\,4\,\bl2\,\bl1$, that is, $2834$.

\section{The involution}\label{sec:inv}
\begin{lemma}\label{lem:hop}
Let $m\ge2$ be even. There is an involution $h$ on the words of $m$ distinct integers such that $h(B)\ne B$, $\pre(h(B))=\pre(B)$, and $h(B)$ has the same entries as $B$.
\end{lemma}
\begin{proof}
Let $B=LaR$, where $a$ is the smallest entry. One of the words $L$ and $R$ has even length, and the other one has odd length. If the one with even length is not empty, we apply $h$ to it, by induction, and do not change the other one. If it is empty, let $h(B)=RaL$. Since $L$ or $R$ is empty, $\pre(RaL)=\pre(LaR)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $n$ be odd, and let $f$ be a left half. We list its pairs $(c_1,B_1),\dots,(c_k,B_k)$ now such that $|c_1|>\dots>|c_k|$. The size of a pair is $1+|B_i|$. The sum of the sizes is $n$. Let $i$ be the largest index such that the sum of the sizes of the pairs $i,\dots,k$ is odd. Then the size of the pair $i$ is odd: if $i<k$, then the sum of the sizes of the pairs $i+1,\dots,k$ is even. So $|B_i|$ is even. We replace the pair $(c_i,B_i)$ by
\[
 (\bl{c_i},\emptyset)\ \text{ if }B_i=\emptyset,\qquad\text{and by}\qquad(c_i,h(B_i))\ \text{ if }B_i\ne\emptyset .
\]
The result is again a set of pairs that belongs to a left half. The sizes, the absolute values $|c_j|$, and the index $i$ do not change. So this defines an involution on $B_n$, and it has no fixed point because $c_i\ne0$. The chunk of the pair does not change either: $C(c,\emptyset)=C(\bl c,\emptyset)$ is the word with the single entry $-|c|$, and $\pre(h(B_i))=\pre(B_i)$. By Lemma~\ref{lem:struct}, the involution preserves $\sB$. So every fiber of $\sB$ has an even number of elements.
\end{proof}

\section{Elements with many descents}\label{sec:desc}
Let $v_1\cdots v_n$ be the left half of $v\in B_n$. The right descents of $v$ are the indices $i<n$ with $v_i>v_{i+1}$, and the index $n$ if $v_n>0$.

\begin{proof}[Proof of Proposition~\ref{prop:desc}]
Let $v=\sB(w)$, and list the pairs of $w$ as in the proof of Theorem~\ref{thm:main}. Let $m_i=|B_i|$. We bound the number of descents of $v$.

In a word $\pre(B)$, an entry whose node in the tree has a child is followed by a child, and this is an ascent. So the number of descents in $\pre(B)$ is at most the number of leaves minus one if $B\ne\emptyset$. A binary tree with $m\ge1$ nodes has at most $(m+1)/2$ leaves, with equality if and only if every node has $0$ or $2$ children. So $\pre(B_i)$ has at most $(m_i-1)/2$ descents if $m_i\ge1$. In a chunk with $c_i<0$ there is one more ascent, from $c_i$ to $\pre(B_i)$. A chunk with $c_i>0$ has the same descents in the reverse order, and it ends with an ascent to $\bl{c_i}$.

Now consider the last entry of the $i$-th chunk and the first entry of the next chunk. If $c_i>0$ or $m_i=0$, then the last entry is $-|c_i|$. If $c_{i+1}<0$ or $m_{i+1}=0$, then the first entry of the next chunk is $-|c_{i+1}|>-|c_i|$. So there can only be a descent between the two chunks if $c_i<0$ and $m_i\ge1$, or if $c_{i+1}>0$ and $m_{i+1}\ge1$. We assign the descent to the chunk $i$ in the first case and otherwise to the chunk $i+1$. If $v_n>0$, then $c_k<0$ and $m_k\ge1$, and we assign the descent $n$ to the last chunk. Then a chunk has at most $(m_i-1)/2+1=(m_i+1)/2$ descents if $m_i\ge1$, and none if $m_i=0$. The sum of the numbers $(m_i+1)/2$ is $n/2$.

Suppose that $v$ has $n/2$ descents. Then every chunk has $m_i\ge1$ and has exactly $(m_i+1)/2$ assigned descents. The first chunk has $c_1<0$, because no descent before it can be assigned to it. If $c_i<0$, then the descent behind the chunk $i$ is assigned to it, and so $c_{i+1}<0$. So all $c_i$ are negative, and $v_1\cdots v_n$ is the product of the words $c_i\,\pre(B_i)$. Moreover, in the tree of each $B_i$ every node has $0$ or $2$ children, and each leaf is followed by a descent.

We show that the pairs are determined by $v$. We write $+$ for an index $i$ that is not a descent and $-$ for a descent. The $+$ are the entries $c_i$ and the nodes with two children, and the $-$ are the leaves. By induction on the tree, the preorder reading of a binary tree in which every node has $0$ or $2$ children contains one more leaf than nodes with two children, and every proper prefix contains at least as many nodes with two children as leaves. So the signs of a word $c_i\,\pre(B_i)$ contain as many $+$ as $-$, and every nonempty proper prefix contains more $+$ than $-$. This determines the end of every chunk. The tree of $B_i$ is determined by its preorder reading and the signs. So $w$ is determined by $v$.
\end{proof}

The numbers of the elements in Proposition~\ref{prop:desc}, which are asked for in \cite[Question~9.4]{defant}, are $2$, $26$, and $850$ for $n=2$, $4$, and $6$. We computed them by enumeration and do not have a formula.

\section{The formal proof}\label{sec:lean}
Theorem~\ref{thm:main} and Corollary~\ref{cor:one} are formalized in Lean~4. Proposition~\ref{prop:desc} is not formalized; we checked it by computer for $n\le6$. The files are in the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}, commit \texttt{8ceea14b40f341ecd4eaa294ef8956fb76bc63a5}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. The main statements are as follows, with some symbols written in ASCII.
{\small
\begin{verbatim}
def IsB (n : Nat) (w : Equiv.Perm (Fin (2 * n))) : Prop :=
  forall i, w (rev n i) = rev n (w i)

abbrev Fiber (n : Nat) (v : Fin n -> Int) : Type :=
  { w : Equiv.Perm (Fin (2 * n)) // IsB n w /\ sB n w = v }

theorem even_card_fiber (n : Nat) (hn : Odd n) (v : Fin n -> Int) :
    Even (Fintype.card (Fiber n v))

theorem card_fiber_ne_one (n : Nat) (hn : Odd n) (v : Fin n -> Int) :
    Fintype.card (Fiber n v) != 1
\end{verbatim}
}
Here \texttt{rev n i} is $2n-1-i$, since the indices start with $0$. The function \texttt{sB n w} is the left half of $\sB(w)$ with the values $-n,\dots,-1,1,\dots,n$, and $v$ can be any function, so the elements of $B_n$ are included. The definition of \texttt{sB} in \path{Proofs/StackB.lean} uses the postorder as in Section~\ref{sec:map}: \texttt{comp} is the condition \eqref{eq:comp}, \texttt{before} is the relation $\prec$, \texttt{rank} is the number of the values before a given value, and \texttt{sBVal} returns the value of a given rank. The equality of this definition with the definition by congruences is \cite[Equation~(4)]{defant} and is not formalized. We also compared the condition \eqref{eq:comp} by computer with the insertion algorithm of \cite[Section~6.1]{defant} for all elements of $B_n$ with $n\le6$.

Lemma~\ref{lem:struct} is \path{sBf_eq_out} in \path{Proofs/StackBBlocks.lean}, the map $h$ is \path{T.hop} in \path{Proofs/StackBTree.lean}, and the involution is \path{inv} in \path{Proofs/StackBMain.lean}. The file \path{Proofs/Check/StackB.lean} checks the first two steps of the orbit of $82345671$ in \cite[proof of Theorem~7.2]{defant} and prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

We searched for earlier proofs on 25 December 2026 (arXiv, Zenodo, GitHub, and the web) and did not find any. We also searched the texts of the papers that cite \cite{defant}, as far as we could access them, and none of them treats these conjectures.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}